\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Finite-Dimensional Vector Spaces: Steinitz Exchange Lemma, Basis Cardinality Invariance, and the Rank--Nullity Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{LinearAlgebra.lean}, namespace \texttt{LinearAlgebra}) of the core structure theory of finite-dimensional vector spaces over an arbitrary field $K$. Built from scratch with zero Mathlib or external imports, we define fields (\texttt{Field}), abelian groups (\texttt{AbGroup}), vector spaces (\texttt{VecSpace}), subspaces (\texttt{Subspace}), linear maps and isomorphisms (\texttt{LinearMap}, \texttt{LinearEquiv}), finite linear combinations (\texttt{linComb}, \texttt{zipComb}), linear span (\texttt{Span}), linear independence (\texttt{LinIndep}), bases (\texttt{IsBasis}), and finite dimensionality (\texttt{HasDim}). We machine-check: (i) the Steinitz Exchange Lemma in full sublist-preserving span-equality form (\texttt{steinitz\_exchange}); (ii) basis cardinality invariance (\texttt{basis\_card\_eq}) and uniqueness of dimension (\texttt{hasDim\_unique}); (iii) shrinking a spanning set to a basis (\texttt{shrink\_to\_basis}), basis existence (\texttt{exists\_basis}), and basis extension (\texttt{extend\_to\_basis}); (iv) finite-dimensionality of every subspace (\texttt{subspace\_has\_basis}) and the Rank--Nullity Theorem (\texttt{rank\_nullity}); (v) equivalence of injectivity, surjectivity, and bijectivity for linear maps between equidimensional spaces (\texttt{fin\_dim\_inj\_iff\_surj}); and (vi) the subspace dimension formula $\dim(U + W) + \dim(U \cap W) = \dim U + \dim W$ (\texttt{subspace\_dim\_sum\_inter}), derived by applying Rank--Nullity to $(u, w) \mapsto u - w$. We also include a concrete witness verifying $\dim_{\mathbb{F}_2}(\mathbb{F}_2^2) = 2$ (\texttt{gf2\_prod\_dim\_two}). All 32 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with several core results using fewer).
\end{abstract}


\section{Introduction}
The dimension theory of finite-dimensional vector spaces rests on a tight chain of algebraic theorems: the Steinitz exchange lemma \cite{steinitz1913}, well-definedness of dimension, existence and extension of bases, the rank--nullity theorem for linear maps, the equivalence of injectivity and surjectivity between equidimensional spaces, and Grassmann's subspace dimension formula \cite{halmos1974,hoffman1971,axler2015}. While these results are standard in linear algebra textbooks, formalizing them cleanly without external libraries requires careful choices in representing finite linear combinations, subspace subtypes, and inductive exchange steps.

This manuscript accompanies a single-file Lean~4.37.1 formalization (\texttt{LinearAlgebra.lean}, namespace \texttt{LinearAlgebra}) with zero Mathlib or external package dependencies. Every definition and theorem is verified directly against the Lean~4.37.1 kernel; the verbatim verification output and 32-declaration \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Algebraic Structures and Linear Combinations}

We begin with minimal typeclasses for fields and vector spaces over arbitrary universe levels.

\begin{definition}[Fields, Abelian Groups, and Vector Spaces]
\leavevmode
\begin{enumerate}
\item A \emph{field} (\texttt{Field K}) consists of operations $+, -, \cdot, (\cdot)^{-1}$ and constants $0, 1$ satisfying the commutative ring axioms, $0 \ne 1$, and $a \cdot a^{-1} = 1$ for all $a \ne 0$.
\item An \emph{abelian group} (\texttt{AbGroup V}) supplies vector addition \texttt{vadd}, zero \texttt{vzero}, and negation \texttt{vneg}, with \texttt{vsub x y := vadd x (vneg y)}.
\item A \emph{vector space} (\texttt{VecSpace K V}) extends \texttt{AbGroup V} with scalar multiplication \texttt{smul : K -> V -> V} satisfying the unit, associativity, and distributivity laws.
\end{enumerate}
\end{definition}

Separating \texttt{AbGroup V} from \texttt{VecSpace K V} keeps vector addition, zero, and negation free of field-parameter ambiguity while allowing a single type to carry vector space structures over distinct fields. From these axioms we prove the standard cancellation laws, the field zero-product law $ab = 0 \implies a = 0 \lor b = 0$ (\texttt{Field.mul\_eq\_zero}), and the scalar zero-product equivalence $a \cdot x = 0 \iff a = 0 \lor x = 0$ (\texttt{VecSpace.smul\_eq\_zero\_iff}). Product vector spaces $V \times W$ (\texttt{prodVecSpace}) and subspace subtypes $\{x : V \mid U(x)\}$ (\texttt{subspaceVecSpace}) inherit \texttt{VecSpace} instances automatically.

\begin{definition}[Subspaces, Linear Maps, and Isomorphisms]
A \emph{subspace} $U \le V$ (\texttt{Subspace K V}) is a predicate \texttt{carrier : V -> Prop} closed under $0$, addition, and scalar multiplication. We define \texttt{Subspace.bot} ($\{0\}$), \texttt{Subspace.top} ($V$), sum $U + W$ (\texttt{Subspace.add}), and intersection $U \cap W$ (\texttt{Subspace.inter}). A \emph{linear map} $T : V \to W$ (\texttt{LinearMap K V W}) preserves addition and scalar multiplication; we define its kernel $\ker T$ (\texttt{LinearMap.ker}), image $\operatorname{range} T$ (\texttt{LinearMap.range}), and predicates \texttt{Injective}, \texttt{Surjective}, and \texttt{Bijective}, proving that $T$ is injective iff $\ker T = \{0\}$ (\texttt{LinearMap.injective\_iff\_ker\_eq\_bot}). A \emph{linear equivalence} (\texttt{LinearEquiv K V W}) augments a linear map with a two-sided inverse function.
\end{definition}

\begin{definition}[Linear Combinations, Span, Independence, and Bases]
For a list of scalar--vector pairs $l : \mathsf{List}(K \times V)$, define \texttt{linComb l} recursively as $\sum_{(a,v) \in l} a \cdot v$. For aligned lists of scalars $cs : \mathsf{List}\,K$ and vectors $vs : \mathsf{List}\,V$, define
\[
\mathrm{zipComb}(cs, vs) := \mathrm{linComb}(\mathrm{zip}(cs, vs)).
\]
We establish linearity under append (\texttt{linComb\_append}, \texttt{zipComb\_append}), coefficient addition (\texttt{zipComb\_add}), scalar multiplication (\texttt{zipComb\_smul}), and linear maps (\texttt{map\_linComb}, \texttt{map\_zipComb}). Given $L : \mathsf{List}\,V$:
\begin{itemize}
\item $v \in \mathrm{Span}_K(L)$ (\texttt{InSpan K L v}) iff there exists $cs : \mathsf{List}\,K$ with $|cs| = |L|$ and $\mathrm{zipComb}(cs, L) = v$; this forms a subspace \texttt{Span K L}.
\item $L$ is \emph{spanning} (\texttt{Spanning K L}) iff $\forall v \in V,\, \mathrm{InSpan}_K(L, v)$.
\item $L$ is \emph{linearly independent} (\texttt{LinIndep K L}) iff for every $cs : \mathsf{List}\,K$ with $|cs| = |L|$, $\mathrm{zipComb}(cs, L) = 0$ implies every entry of $cs$ is $0$.
\item $B$ is a \emph{basis} (\texttt{IsBasis K B}) iff \texttt{LinIndep K B} and \texttt{Spanning K B}.
\item $V$ has \emph{dimension $n$} (\texttt{HasDim K V n}) iff there exists a basis $B$ of $V$ with $|B| = n$.
\end{itemize}
\end{definition}

We note a useful structural characterization: a list $v :: L$ is linearly independent iff $v \notin \mathrm{Span}_K(L)$ and $L$ is linearly independent (\texttt{linIndep\_cons\_iff}). As immediate consequences, linear independence is preserved under permutations (\texttt{linIndep\_of\_perm}) and sublists (\texttt{linIndep\_of\_sublist}), and linearly independent lists are duplicate-free (\texttt{linIndep\_nodup}). Moreover, span membership and linear independence inside a subspace subtype agree identically with their images in the ambient space (\texttt{inSpan\_val\_iff}, \texttt{linIndep\_val\_iff}).

\section{Steinitz Exchange Lemma, Dimension Invariance, and Basis Extension}

The centerpiece of the combinatorial theory is the Steinitz exchange lemma, formalized using Lean's \texttt{List.Sublist} relation so that both cardinality and order-preserving containment are tracked simultaneously without requiring duplicate-freeness hypotheses on the spanning list $S$.

\begin{theorem}[Steinitz Exchange Lemma \cite{steinitz1913}]
Let $I, S : \mathsf{List}\,V$ with \texttt{LinIndep K I} and $\mathrm{InSpan}_K(S, v)$ for every $v \in I$. Then there exists a sublist $S' \sqsubseteq S$ (\texttt{S'.Sublist S}) such that
\[
|I| + |S'| = |S| \qquad\text{and}\qquad \mathrm{Span}_K(I \mathbin{+\!+} S') = \mathrm{Span}_K(S)
\]
(\texttt{steinitz\_exchange}).
\end{theorem}
\begin{proof}
We proceed by induction on $I$. For $I = []$, take $S' = S$. For $I = v :: I'$, \texttt{linIndep\_cons\_iff} yields $v \notin \mathrm{Span}_K(I')$ and \texttt{LinIndep K I'}. By the induction hypothesis, there exists $S_1 \sqsubseteq S$ with $|I'| + |S_1| = |S|$ and $\mathrm{Span}_K(I' \mathbin{+\!+} S_1) = \mathrm{Span}_K(S)$. Since $v \in \mathrm{Span}_K(S) = \mathrm{Span}_K(I' \mathbin{+\!+} S_1)$, write
\[
v = \mathrm{zipComb}(c_I, I') + \mathrm{zipComb}(c_S, S_1)
\]
with $|c_I| = |I'|$ and $|c_S| = |S_1|$. The coefficients $c_S$ cannot all be zero, for otherwise $v \in \mathrm{Span}_K(I')$, a contradiction. Split $c_S = c_1 \mathbin{+\!+} a :: c_2$ with $a \ne 0$ (\texttt{exists\_nonzero\_split}) and split $S_1 = T_1 \mathbin{+\!+} s :: T_2$ at the matching position (\texttt{list\_split\_at\_len}). Setting $S' = T_1 \mathbin{+\!+} T_2$ gives $S' \sqsubseteq S_1 \sqsubseteq S$ and $|v :: I'| + |S'| = |I'| + |S_1| = |S|$. Solving for $s$ using $a^{-1}$ (\texttt{inSpan\_split\_solve}) shows that $s$ lies in $\mathrm{Span}_K((v :: I') \mathbin{+\!+} S')$, while $v$ lies in $\mathrm{Span}_K(I' \mathbin{+\!+} S_1)$. Therefore $\mathrm{Span}_K((v :: I') \mathbin{+\!+} S') = \mathrm{Span}_K(I' \mathbin{+\!+} S_1) = \mathrm{Span}_K(S)$.
\end{proof}

Several fundamental corollaries follow directly:

\begin{corollary}[Cardinality Bound, Dimension Invariance, and Basis Criteria]
\leavevmode
\begin{enumerate}
\item If \texttt{LinIndep K I} and \texttt{Spanning K S}, then $|I| \le |S|$ (\texttt{card\_le\_of\_linIndep\_spanning}).
\item Any two finite bases $B_1, B_2$ of $V$ satisfy $|B_1| = |B_2|$ (\texttt{basis\_card\_eq}); hence if \texttt{HasDim K V n} and \texttt{HasDim K V m}, then $n = m$ (\texttt{hasDim\_unique}).
\item If $B$ is a basis of $V$, then any spanning list $S$ with $|S| = |B|$ is linearly independent (\texttt{linIndep\_of\_spanning\_card\_eq}), and any linearly independent list $I$ with $|I| = |B|$ is spanning (\texttt{spanning\_of\_linIndep\_card\_eq}).
\end{enumerate}
\end{corollary}

\begin{theorem}[Shrinking, Existence, and Basis Extension]
\leavevmode
\begin{enumerate}
\item Every finite spanning list $S$ contains a sublist $B \sqsubseteq S$ that is a basis of $V$ (\texttt{shrink\_to\_basis}); hence every finitely spanned space has a finite basis (\texttt{exists\_basis}).
\item If \texttt{LinIndep K I} and \texttt{Spanning K S}, then there exists $S' \sqsubseteq S$ such that $I \mathbin{+\!+} S'$ is a basis of $V$ (\texttt{extend\_to\_basis}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), induct on $S$: given a basis $B$ of the tail's span, drop the head $v$ if $v \in \mathrm{Span}_K(B)$ and prepend $v$ otherwise. For (2), first shrink $S$ to a basis $B \sqsubseteq S$ and apply \texttt{steinitz\_exchange} to $I$ and $B$ to obtain $S' \sqsubseteq B \sqsubseteq S$ such that $I \mathbin{+\!+} S'$ spans $V$ and has length $|B|$; by \texttt{linIndep\_of\_spanning\_card\_eq}, $I \mathbin{+\!+} S'$ is also linearly independent.
\end{proof}

\section{The Rank--Nullity Theorem and Consequences}

\begin{lemma}[Subspaces of Finite-Dimensional Spaces]
If \texttt{HasDim K V n} and $U \le V$ is any subspace, then there exists $m \le n$ with
$\mathrm{HasDim}_K(U, m)$ (\texttt{subspace\_has\_basis}).
\end{lemma}
\begin{proof}
Starting from the empty linearly independent list $L = []$ in $U$, repeatedly test via excluded middle whether $L$ spans $U$. If not, pick $u \in U \setminus \mathrm{Span}_K(L)$ and replace $L$ by $u :: L$. By \texttt{linIndep\_val\_iff} and \texttt{card\_le\_of\_linIndep\_spanning}, the length of every linearly independent list in $U$ is bounded above by $n$, so the measure $n - |L|$ strictly decreases at each step and the recursion terminates in a basis of $U$ of length $m \le n$.
\end{proof}

\begin{theorem}[Rank--Nullity Theorem]
Let \texttt{HasDim K V n} and let $T : V \to W$ be a linear map into an arbitrary vector space $W$ over $K$. Then there exist $k, r \in \mathbb{N}$ such that
\[
\mathrm{HasDim}_K(\ker T, k),\qquad \mathrm{HasDim}_K(\operatorname{range} T, r),\qquad k + r = n
\]
(\texttt{rank\_nullity}). Consequently, for any explicit dimensions $k, r$ of $\ker T$ and $\operatorname{range} T$, we have $k + r = n$ (\texttt{rank\_nullity\_eq}).
\end{theorem}
\begin{proof}
By \texttt{subspace\_has\_basis}, choose a basis $B_{\ker}$ of $\ker T$ with $|B_{\ker}| = k \le n$. Lifting $B_{\ker}$ into $V$ gives a linearly independent list that extends via \texttt{extend\_to\_basis} to a basis $B_{\ker}^{\mathrm{val}} \mathbin{+\!+} E$ of $V$. By \texttt{basis\_card\_eq}, $k + |E| = n$. Let $B_{\mathrm{img}}$ be the list of elements $\langle T(e), \langle e, \mathsf{rfl}\rangle\rangle \in \operatorname{range} T$ for $e \in E$.
\begin{itemize}
\item \emph{Linear independence:} If $\mathrm{zipComb}(cs, B_{\mathrm{img}}) = 0$, then $T(\mathrm{zipComb}(cs, E)) = 0$, so $\mathrm{zipComb}(cs, E) \in \ker T$ equals $\mathrm{zipComb}(ds, B_{\ker}^{\mathrm{val}})$ for some $ds$. Thus $\mathrm{zipComb}(-ds \mathbin{+\!+} cs, B_{\ker}^{\mathrm{val}} \mathbin{+\!+} E) = 0$, and linear independence of the extended basis forces every entry of $cs$ to vanish.
\item \emph{Spanning:} Given $w = T(v) \in \operatorname{range} T$, expand $v = \mathrm{zipComb}(c_1, B_{\ker}^{\mathrm{val}}) + \mathrm{zipComb}(c_2, E)$. Applying $T$ annihilates the first term and yields $w = \mathrm{zipComb}(c_2, E.\mathrm{map}\,T)$, showing $w \in \mathrm{Span}_K(B_{\mathrm{img}})$.
\end{itemize}
Hence $B_{\mathrm{img}}$ is a basis of $\operatorname{range} T$ of length $r = |E|$, giving $k + r = n$.
\end{proof}

\begin{theorem}[Injectivity, Surjectivity, and Bijectivity Equivalence]
If \texttt{HasDim K V n}, \texttt{HasDim K W n}, and $T : V \to W$ is linear, then
\[
(T.\mathrm{Injective} \iff T.\mathrm{Surjective}) \;\land\; (T.\mathrm{Injective} \iff T.\mathrm{Bijective})
\]
(\texttt{fin\_dim\_inj\_iff\_surj}).
\end{theorem}
\begin{proof}
We establish $\mathrm{HasDim}_K(\ker T, 0) \iff T.\mathrm{Injective}$ (\texttt{ker\_dim\_zero\_iff\_inj}) and, for any $r$-dimensional image inside an $n$-dimensional codomain, $r = n \iff T.\mathrm{Surjective}$ (\texttt{range\_dim\_eq\_iff\_surj}, derived from \texttt{subspace\_dim\_eq\_iff\_top}). Given $k + r = n$ from \texttt{rank\_nullity}, we have $k = 0 \iff r = n$, yielding both equivalences immediately.
\end{proof}

\begin{theorem}[Subspace Dimension Formula]
Let $U, W \le V$ be finite-dimensional subspaces of any vector space $V$ over $K$ (not assumed finite-dimensional) with \texttt{HasDim K U d\_U} and \texttt{HasDim K W d\_W}. Then there exist $d_{\mathrm{sum}}, d_{\mathrm{inter}} \in \mathbb{N}$ such that
\[
\mathrm{HasDim}_K(U + W, d_{\mathrm{sum}}),\qquad \mathrm{HasDim}_K(U \cap W, d_{\mathrm{inter}}),\qquad d_{\mathrm{sum}} + d_{\mathrm{inter}} = d_U + d_W
\]
(\texttt{subspace\_dim\_sum\_inter}). For any explicit dimensions, $d_{\mathrm{sum}} + d_{\mathrm{inter}} = d_U + d_W$ (\texttt{subspace\_dim\_sum\_inter\_eq}).
\end{theorem}
\begin{proof}
We prove that dimension is invariant under linear equivalence (\texttt{hasDim\_of\_equiv}) and additive on product spaces, $\mathrm{HasDim}_K(V \times W, n + m)$ (\texttt{hasDim\_prod}), via the basis $B_V.\mathrm{map}(\cdot, 0) \mathbin{+\!+} B_W.\mathrm{map}(0, \cdot)$. Consider the linear map $\Delta : U \times W \to V$ defined by $\Delta(u, w) = u - w$ (\texttt{subMap}). We show $\operatorname{range} \Delta = U + W$ (\texttt{range\_subMap\_eq\_add}) and construct an explicit linear isomorphism $\ker \Delta \cong U \cap W$ sending $(u, w) \mapsto u$ with inverse $x \mapsto (x, x)$ (\texttt{kerSubMapEquivInter}). Applying \texttt{rank\_nullity} to $\Delta$ yields $\dim(U \cap W) + \dim(U + W) = d_U + d_W$.
\end{proof}

Finally, to confirm that the axiomatization is non-vacuous and inhabited, we construct the two-element field $\mathbb{F}_2$ on \texttt{Bool} (\texttt{gf2Field}), prove that every field is $1$-dimensional over itself (\texttt{field\_hasDim\_one}), and deduce $\dim_{\mathbb{F}_2}(\mathbb{F}_2^2) = 2$ (\texttt{gf2\_prod\_dim\_two}) via \texttt{hasDim\_prod}.

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{LinearAlgebra.lean} (1{,}546 lines, 64{,}272 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}s, and zero custom axioms. Table~\ref{tab:axioms} lists all 32 audited declarations from \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Lean Declaration (\texttt{LinearAlgebra.*}) & Verified Axioms \\
\midrule
\texttt{Field.mul\_eq\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{VecSpace.smul\_eq\_zero\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{LinearMap.injective\_iff\_ker\_eq\_bot} & \texttt{propext, Quot.sound} \\
\texttt{linComb\_append} & \texttt{propext} \\
\texttt{map\_linComb} & \texttt{propext} \\
\texttt{zipComb\_append} & \texttt{propext} \\
\texttt{zipComb\_add} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{map\_zipComb} & \texttt{propext} \\
\texttt{linIndep\_cons\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{linIndep\_of\_perm} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{linIndep\_of\_sublist} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{linIndep\_nodup} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{steinitz\_exchange} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{card\_le\_of\_linIndep\_spanning} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{basis\_card\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{hasDim\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{shrink\_to\_basis} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{exists\_basis} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{linIndep\_of\_spanning\_card\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{spanning\_of\_linIndep\_card\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{extend\_to\_basis} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{subspace\_has\_basis} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{rank\_nullity} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{rank\_nullity\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{ker\_dim\_zero\_iff\_inj} & \texttt{propext, Quot.sound} \\
\texttt{range\_dim\_eq\_iff\_surj} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fin\_dim\_inj\_iff\_surj} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{hasDim\_of\_equiv} & \texttt{propext} \\
\texttt{hasDim\_prod} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{subspace\_dim\_sum\_inter} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{subspace\_dim\_sum\_inter\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{gf2\_prod\_dim\_two} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 32-declaration Lean~4.37.1 kernel axiom audit of \texttt{LinearAlgebra.lean} (verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}